\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.07in,top=0.96in,bottom=1.01in,footskip=29pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
  \pdftrailerid{}
\fi
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Zero-Error Capacity in Directed Network Coding: Separation from Vanishing Error and Discontinuity under Edge Removal},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Capacity regions of noiseless directed acyclic networks with independent sources},
  pdfkeywords={network coding, zero error, vanishing average error, edge removal, conditional information inequalities}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Rzero}{\mathcal R_0}
\newcommand{\Rvan}{\mathcal R_{\mathrm{van}}}
\newcommand{\boxrates}{\mathcal B}
\newcommand{\field}{\mathbb F}
\newcommand{\M}{\mathcal M}
\newcommand{\bits}{\mathbb F_2}
\newcommand{\one}{\mathbf 1}
\newcommand{\pad}{\operatorname{pad}}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}

\title{\vspace{-2.7em}\LARGE\bfseries Zero-Error Capacity in Directed Network Coding\\[5pt]
       \large\mdseries Separation from Vanishing Error and Discontinuity under Edge Removal}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\hspace{0.34em} and Peiwei Wu}
\date{December 26, 2026}

\begin{document}
\maketitle
\vspace{-1.1em}
\begin{abstract}
We give a negative answer to the question of whether vanishing average error and zero error always give the same capacity region in noiseless directed network coding.
On an acyclic network with four independent sources and seven receivers, requiring zero error reduces the maximum sum rate from $72$ to $215/3$ bits per use, even with unrestricted relay functions.
Under vanishing average block error the closed region is the box with upper corner $(24,12,12,24)$ in source order $(C,X,Y,K)$.
At zero error the sole additional constraint is $2r_C+2r_X+2r_Y+3r_K\le167$.
We derive this bound by counting disjoint rectangles of received words at each block length.
Four short binary linear codes attain the new face, while two points on a line over $\field_8$ and a syndrome for missing slopes attain the full corner with vanishing error.
In an augmented network, four bits per block on one edge restore the corner in the zero-error closure.
The two regions coincide at every positive capacity of this edge, but only the zero-error region jumps at deletion.
\end{abstract}

\section{Introduction}\label{sec:intro}
Langberg and Effros asked whether every rate achievable with vanishing average error on a noiseless network is also achievable with zero error~\cite{LE11,LE20}.
If a single encoder sees the entire input, it can recognize the tuples on which a code fails.
Separate sources face a different problem.
Each source can discard some of its messages, but the retained tuples must still form a Cartesian product.
Even a sparse set of failures can meet every large product.
A capacity gap requires a stronger obstruction that survives a redesign of every operation in the network.

We give a directed acyclic network $G$ for which the two capacities differ.
In source order $(C,X,Y,K)$, put
\[
 b=(24,12,12,24),\qquad \boxrates=\prod_i[0,b_i],\qquad
 F(r)=2r_C+2r_X+2r_Y+3r_K .
\]
Rates are in bits per network use.
Let $\Rzero$ and $\Rvan$ denote the closed zero-error and vanishing-average-error regions, respectively.

\begin{theorem}\label{thm:main}
The network $G$ of Section~\ref{sec:graph} has $21$ vertices, $41$ directed edges and longest path length three. Its capacity regions are
\[
 \boxed{\displaystyle \Rzero(G)=\boxrates\cap\{r:F(r)\le 167\},
             \qquad \Rvan(G)=\boxrates.}
\]
The maximum sum rate is $215/3$ at zero error and $72$ at vanishing error.
Along $r=\lambda b$, the respective maxima of $\lambda$ are $167/168$ and $1$.
\end{theorem}

Since $F(b)=168$, zero error excludes a neighborhood of $b$.
The same separation holds for $72$ equal-rate messages at four sites with all edges of unit capacity (Section~\ref{sec:binary}).
In a related network one edge lets an observer of $X,Y$ advise the relay for $X$.
Four bits over a whole block suffice to restore $b$ in the zero-error closure.
At any fixed capacity $\delta>0$ of this edge the two regions coincide. One can trade up to $\min\{\delta,12\}$ bits per use of $X$ for the same rate of $Y$ (Sections~\ref{sec:helper} and~\ref{sec:further}).

\heading{From a conditional inequality to a network}
Two encoders produce $A=A(C,X)$ and $B=B(C,Y)$.
For a fixed $c$, combining any possible value of $A$ with any possible value of $B$ gives a legal pair.
A receiver required to recover $C$ exactly from the pair therefore forces the resulting rectangles to be disjoint for different $c$.
In entropy terms, source independence and exact decoding give
\[
 I(A;B\mid C)=0,\qquad H(C\mid A,B)=0.
\]
Under these hypotheses Kaced and Romashchenko~\cite[Theorem~2]{KR11} proved that for every fourth variable $Z$,
\[
 I(C;Z)\le I(C;Z\mid A)+I(C;Z\mid B)+I(A;B).
\]
This is (I3) in~\cite[Theorem~1]{KR13}.
The proof resamples the observations independently given $(C,Z)$.
In their geometric example, two points are drawn independently on a random line, then a random parabola is drawn through the points~\cite[Sec.~IV-B]{KR13}.
Slepian--Wolf coding gives an almost-entropic violation of (I3)~\cite[Sec.~V-A, Lemma~4 and Theorem~5]{KR13}.
We use a monic quadratic and a binary syndrome adapted to the coincident points.

An entropy vector alone does not specify a network whose receivers demand only original messages.
Chan and Grant~\cite[Fig.~2 and Theorems~1--2]{CG08} use auxiliary sessions to impose entropy constraints.
For their induced tuples, almost entropicity characterizes both asymptotic admissibility and achievability.
In our network the placement of the two encoders enforces the product structure in \emph{each} block.

For the zero-error converse, we may give three receivers the common word $W$ and the fourth independent message $K$.
With $(W,K)$ fixed, one must recover $X$ from $(C,Y)$ and another $Y$ from $(C,X)$.
Thus no two admissible pairs $(x,y)$ in a slice $C=c$ can share either coordinate.
If the resulting matching consists of $t$ pairs $(x_i,y_i)$, source independence makes every crossing $(x_i,y_j)$ a legal input at $c$.
A crossing may change $W$, but the receiver of $A,B$ never sees $W$.
To recover $(C,X,Y)$ it must distinguish all $t^2$ crossings, whose images fill a rectangle disjoint from those of the other slices.

At fixed $(W,K)$ the third receiver recovers $C$ from $(X,Y)$.
Three more receivers recover $K$ from $W$ with different side information, bounding the total sizes of the projections onto $A,B,C$ as $K$ varies.
Section~\ref{sec:count} turns these bounds into the extra inequality. Appendix~\ref{sec:entropy} gives its entropy counterpart with $Z=(W,K)$.

The code in Section~\ref{sec:field} exploits exactly the distinction between a matching and its completion.
Crossing two valid pairs can make the two points coincide, leaving the slope undetermined.
A short syndrome protects the missing slopes with high probability, even though the encoder does not know their positions.
In the zero-error codes of Section~\ref{sec:binary}, one XOR supplies two receivers with complementary side information.

\heading{Where the model matters}
Equality holds for colocated sources and for index coding~\cite[Theorems~1--2]{LE11}, and for undirected networks~\cite[Corollary~2]{LEund}.
The finite-block reduction to index coding in~\cite[Theorem~1]{EEL} matches the auxiliary rates exactly.
Allowing slack in those rates complicates the reverse implication for closed regions, as explained in~\cite[Secs.~V--VI]{EEL}.
Here the four sources occupy distinct vertices and the edges are directed.
In the six-vertex adder example~\cite[Theorem~1]{Mergen}, routing attains both symmetric capacities when all relays are free.
A separation arises there when one relay must factor through the coordinatewise integer adder.
Our converse applies to every choice of the local maps, including nonlinear maps acting jointly on whole blocks.

The accompanying Lean~4 development proves the four numbered results, including the two helper constructions of Section~\ref{sec:helper}. The refinements in Section~\ref{sec:further} are proved here analytically.

\section{The model and the network}\label{sec:graph}

In a block of positive integer length $n$, an edge of capacity $u$ carries one word from at most $2^{nu}$ possibilities.
Each source $i$ holds a uniform message in a nonempty finite set $\M_i$, independently of the other sources.
A vertex may compute a separate function of all its local data for each outgoing edge.
A sink estimates the original messages it demands.
There is no other communication.
Only the alphabet size on each edge is charged. The maps are fixed before transmission and may depend on $n$.
The existence arguments below impose no time bound on finding these maps and require no message-dependent advice outside the graph.
Write $N_i=|\M_i|$ and $r_i^{(n)}=n^{-1}\log_2 N_i$.
The error probability $\epsilon$ is the probability that at least one estimate is wrong.
Since the demand list is finite, vanishing individual errors and vanishing joint error are equivalent.

A nonnegative vector $r$ is supported if there are codes at strictly increasing lengths $n_j$ with $\liminf_j r_i^{(n_j)}\ge r_i$ for every source $i$.
Each region is the closure of the supported vectors for its error criterion.
For $\Rzero$ every block must have $\epsilon=0$, and for $\Rvan$ we require $\epsilon\to0$.
If the joint law of all random tapes, including shared tapes, is independent of the messages, averaging over the tapes gives a deterministic choice with no greater average error.
At zero error, full support gives one choice good for every input.
We thus use deterministic codes.

\heading{Reading Table~\ref{tab:graph}}
At zero error, $T$ forces disjoint $(A,B)$ rectangles for distinct values of $C$.
Given $(W,K)$, the demands of $T_X,T_Y,T_C$ imply that any two of $C,X,Y$ determine the third.
The last three receivers $L_A,L_B,L_C$ recover $K$ from $W$ with different side information.

\begin{table}[ht]
\centering
\begin{minipage}[t]{.444\linewidth}
\centering
\begin{tabular}[t]{@{}ccc@{}}
\toprule
Edge & Sources at $p_E$ & Capacity \\
\midrule
$A$ & $C,X$ & 26 \\
$B$ & $C,Y$ & 24 \\
$U$ & $C,X,Y$ & 12 \\
$V$ & $X,Y$ & 21 \\
$W$ & $C,X,Y,K$ & 24 \\
\bottomrule
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.536\linewidth}
\centering
\begin{tabular}[t]{@{}ccc@{}}
\toprule
Sink & Observations & Demands \\
\midrule
$T$   & $A,B$     & $C,X,Y$ \\
$T_X$ & $W,C,Y,K$ & $X$ \\
$T_Y$ & $W,C,X,K$ & $Y$ \\
$T_C$ & $W,X,Y,K$ & $C$ \\
$L_A$ & $W,A,U$   & $K$ \\
$L_B$ & $W,B,U$   & $K$ \\
$L_C$ & $W,C,V$   & $K$ \\
\bottomrule
\end{tabular}
\end{minipage}
\caption{The five bottlenecks and the seven sinks of $G$. Each occurrence in an input or observation list specifies a separate directed edge.}\label{tab:graph}
\end{table}

The four sources form the first layer.
Each row $E$ on the left specifies two vertices $p_E,q_E$ and the edge $p_E\to q_E$ of the listed capacity.
Each listed source $i$ has an edge of capacity $b_i$ to $p_E$.
For every sink on the right, each observed source $i$ supplies a direct edge of capacity $b_i$, and each observed bottleneck $E$ supplies an edge from $q_E$ of the same capacity as $E$.
There are no other edges.
The four layers have sizes $4,5,5,7$.
There are $13$ source-to-encoder edges, five bottlenecks, $13$ edges out of the $q_E$ and $10$ direct edges.

In the constructions, sources forward their messages and each $q_E$ copies its incoming word.
For a converse we may grant a receiver the listed data because it can simulate its actual inputs from them.
In particular, $q_W$ can send six different functions of $W$, all determined by that one word.
The same reasoning at the encoders gives $A=A(C,X)$ and $B=B(C,Y)$ for every code.

\heading{Individual bounds}
Fix all messages except one.
At $T$ the only dependence on $X$ is through the link from $X$ to $p_A$, and the only dependence on $Y$ is through the link from $Y$ to $p_B$.
At $T_C$ the only dependence on $C$ is through $W$, and at $L_A$ the only dependence on $K$ is through $W$.
In each test the decoder can be right for at most $2^{nb_i}$ values of the remaining message.
Averaging the number of correct choices over the fixed messages gives
\[
 (1-\epsilon) N_i\le 2^{nb_i}.
\]
This yields $\Rvan(G)\subseteq\boxrates$ without any conditional error assumption.

\section{The zero-error converse}\label{sec:count}

Write $N_E$ for the number of distinct words actually sent on bottleneck $E$, over the full message product.
The proof counts completed rectangles for each fixed $(K,W)$, then uses the three receivers of $K$ to pack these counts together.

\begin{lemma}\label{lem:count}
For every finite zero-error code on $G$,
\begin{equation}\label{eq:count}
 N_C^2N_X^2N_Y^2N_K^3\ \le\ N_A N_B N_U^2 N_V N_W^3 .
\end{equation}
\end{lemma}

\begin{proof}
\textit{Completing a matching.}
At $T$, recovery of $(C,X,Y)$ makes $(c,x,y)\mapsto(A(c,x),B(c,y))$ injective.
Thus $A(c,\cdot)$ is injective, since a collision would persist for any common $y$.
Likewise $B(c,\cdot)$ is injective.
The rectangles
\[
 \{A(c,x):x\in\M_X\}\times\{B(c,y):y\in\M_Y\}
\]
are disjoint over $c$, since every combination of $x$ and $y$ is legal.

Fix $k,w$ and write
\[
 S_{kw}=\{(c,x,y): W(c,x,y,k)=w\},\qquad m_{kw}=|S_{kw}|.
\]
Let $a_{kw},b_{kw},c_{kw}$ be the sizes of the images of $S_{kw}$ under $A,B,C$, respectively, with $C$ the first-coordinate projection.
In a fixed $c$ slice the pairs $(x,y)$ form a matching.
A repeated $y$ would contradict $T_X$ and a repeated $x$ would contradict $T_Y$.
If there are $t_c$ pairs, their two images therefore have $t_c$ entries each.
Completing the product of these images gives $t_c^2$ cells in the rectangle for $c$.

The crossed inputs may change $w$, but each output still lies in its respective marginal image set.
The receiver enforcing disjointness, $T$, sees only $A,B$.
Thus the completed products are disjoint inside an $a_{kw}$ by $b_{kw}$ grid.
Cauchy--Schwarz over the nonempty slices gives
\begin{equation}\label{eq:area}
 \sum_c t_c^2\le a_{kw}b_{kw},\qquad
 m_{kw}^2=\Big(\sum_c t_c\Big)^2\le c_{kw}\sum_c t_c^2\le a_{kw}b_{kw}c_{kw}.
\end{equation}
The third missing-message receiver $T_C$ allows at most one $c$ per pair $(x,y)$ in $S_{kw}$.
Multiplying by $m_{kw}\le N_XN_Y$ gives
\begin{equation}\label{eq:cube}
 m_{kw}^3\le N_XN_Y\,a_{kw}b_{kw}c_{kw}.
\end{equation}

\textit{Packing over keys.}
Now fix $w$ and vary $k$.
The sets of pairs $(A,U)$ arising in the fibers $S_{kw}$ are disjoint by exact recovery at $L_A$.
Each set projects onto $a_{kw}$ values of $A$, so it contains at least $a_{kw}$ pairs.
Applying this argument also at $L_B,L_C$ yields
\begin{equation}\label{eq:pack}
 \sum_k a_{kw}\le N_A N_U,\qquad
 \sum_k b_{kw}\le N_B N_U,\qquad
 \sum_k c_{kw}\le N_C N_V.
\end{equation}
The sets of $A$ values alone can overlap.
The two occurrences of $N_U$ require no independence assumption.

\textit{Combining the bounds.}
Take cube roots in~\eqref{eq:cube} and apply H\"older's inequality over $k$.
Using~\eqref{eq:pack} gives
\[
 \Big(\sum_k m_{kw}\Big)^3
 \le N_XN_Y\Big(\sum_k a_{kw}\Big)\Big(\sum_k b_{kw}\Big)\Big(\sum_k c_{kw}\Big)
 \le N_XN_Y(N_A N_U)(N_B N_U)(N_C N_V).
\]
Empty fibers contribute zero.
Summing the resulting bound for $\sum_k m_{kw}$ over the $N_W$ words $w$ counts every source tuple once.
Cubing gives
\[
 (N_C N_X N_Y N_K)^3\le N_W^3 N_X N_Y (N_A N_U)(N_B N_U)(N_C N_V).
\]
Cancellation proves~\eqref{eq:count}.
\end{proof}

Taking binary logarithms and dividing by $n$ now gives
\begin{equation}\label{eq:plane}
 F(r^{(n)})\le 26+24+2\cdot12+21+3\cdot24=167 .
\end{equation}
For any supported rate $r$ and any $\eta>0$, all four rates eventually exceed $r_i-\eta$ simultaneously.
Hence $F(r)\le167+9\eta$.
Sending $\eta$ to zero and using closedness proves the converse for the entire region, including arbitrary independent restrictions of the alphabets and arbitrary changes of code with $n$.

\section{Vanishing error at the full corner}\label{sec:field}

Two bottlenecks account for the gap of one bit per use between $F(b)=168$ and the bound in~\eqref{eq:plane}.
Forgetting the order of each pair $(X_i,Y_i)$ saves $3n$ bits on $V$.
A syndrome for missing slopes costs $2n$ extra bits on $A$, leaving a net saving of $n$ bits per block.

In each coordinate $T$ sees two points on the line specified by $C$.
They determine the line unless they coincide, in which case the slope is unknown.
The other six receivers use a monic quadratic through the points, defined symmetrically in $X_i,Y_i$ even when $X_i=Y_i$.

\heading{The five words}
We work over $\field=\bits[t]/(t^3+t+1)$, a field of eight elements since the cubic has no binary root.
With $m=4n$, the independent uniform messages are
\[
 C=(\alpha,\beta)\in(\field^m)^2,\qquad
 X,Y\in\field^m,\qquad K\in(\field^m)^2.
\]
Each field symbol uses three bits, so these messages have rates $b$.
All field operations on vectors are coordinatewise.
Write
\[
 d=\alpha-X-Y,\qquad e=\beta+XY,\qquad D=(d,e).
\]
The monic quadratic with coefficients $D$ agrees with the line at both abscissae since
\begin{equation}\label{eq:curve}
 z^2+dz+e=\alpha z+\beta+(z-X)(z-Y).
\end{equation}
Let $H_n:\bits^{12n}\to\bits^{2n}$ be a binary linear map on the bits of the slope vector.
We specify its choice below.

\begin{table}[ht]
\centering
\begin{tabular}{@{}clc@{}}
\toprule
Edge & Word & Bits per block \\
\midrule
$A$ & $(X,\alpha X+\beta,H_n(\alpha))$ & $26n$ \\
$B$ & $(Y,\alpha Y+\beta)$ & $24n$ \\
$U$ & $d$ & $12n$ \\
$V$ & Unordered pairs $\{X_i,Y_i\}$ with repetition, in groups of four & $21n$ \\
$W$ & $K+D$ & $24n$ \\
\bottomrule
\end{tabular}
\caption{The code over $\field_8$. Only the first encoder uses the syndrome.}\label{tab:field}
\end{table}

Each word in Table~\ref{tab:field} uses only the inputs in Table~\ref{tab:graph}.
In particular $p_V$ needs only $X,Y$.
There are $8+\binom82=36$ possible unordered pairs in each position.
Encoding four successive indices as one base-$36$ number takes $21$ bits since $36^4=1\,679\,616<2^{21}$.
Thus $V$ carries $21n$ bits in place of the $24n$ bits needed for the ordered pair $(X,Y)$.

\heading{Six exact decoders}
The three receivers with $K$ read $D=W-K$.
Receiver $T_X$ recovers $X=\alpha-Y-d$ and $T_Y$ recovers $Y=\alpha-X-d$.
Receiver $T_C$ obtains $\alpha=d+X+Y$ and $\beta=e-XY$.
Each of $L_A,L_B$ knows $d$ from $U$ and one point $(z,v)$.
Equation~\eqref{eq:curve} gives $e=v-z^2-dz$.
Receiver $L_C$ has $C$ and can compute both $X+Y$ and $XY$ from the unordered pairs.
Thus all three recover $K=W-D$ on every input.

\heading{Where disjointness fails}
For one coordinate, temporarily omit the syndrome and fix $D=(d,e)$.
Each ordered pair $(x,y)$ determines a line by $\alpha=d+x+y$, $\beta=e-xy$.
Conversely the line fixes the sum and product, hence the unordered pair as the multiset of roots of a quadratic.
There are eight singleton slices from $x=y$ and $28$ two-edge matchings from $x\ne y$.
Their completed rectangles have total area $8+28\cdot4=120$.
Yet each observation is a point of the fixed quadratic, giving only $8^2=64$ cells.
Figure~\ref{fig:cross} shows a collision.

\begin{figure}[ht]
\centering
\newcommand{\used}{\bullet}
\newcommand{\shared}{\boxed{\circ}}
\begin{tabular}{@{}c@{\hspace{4em}}c@{}}
$\begin{array}{c|cc}
 x\backslash y&0&1\\ \hline
 0&\shared&\used\\
 1&\used&\circ
\end{array}$
&
$\begin{array}{c|cc}
 x\backslash y&0&u\\ \hline
 0&\shared&\used\\
 u&\used&\circ
\end{array}$\\[4pt]
$\alpha=d+1,\ \beta=e$ & $\alpha=d+u,\ \beta=e$
\end{tabular}
\caption{Two slices for the same quadratic, with $u\notin\{0,1\}$. Filled dots are the original pairs and circles are added by completion. In both boxed cells the receiver sees $(0,e)$ twice, although the slopes differ.}\label{fig:cross}
\end{figure}

\heading{Decoding the line sequence}
From the two point lists $T$ reads $X,Y$.
Where $X_i\ne Y_i$ it divides the difference of the ordinates by $X_i-Y_i$ to obtain $\alpha_i$.
The remaining locations $E=\{i:X_i=Y_i\}$ are known to $T$.
After subtracting the syndrome contribution of the known slopes, it solves for the erased bits.
This succeeds whenever $H_n$ is injective on the binary subspace supported on $E$.
The first point list then yields every $\beta_i$.
On failure the decoder may output any estimate.

\begin{lemma}\label{lem:syndrome}
For every $n\ge1$ there is a binary linear map $H_n:\bits^{12n}\to\bits^{2n}$, fixed before transmission, whose restriction to the bits in $E$ fails to be injective with probability at most $2^{-n/27}$ over independent uniform $X,Y$.
\end{lemma}
\begin{proof}
Injectivity fails precisely when a nonzero kernel vector is supported on the erased positions.
For a fixed set $E$ of $j$ positions there are $2^{3j}-1$ candidates.
A $2n$ by $12n$ matrix of independent fair bits annihilates each candidate with probability $2^{-2n}$.
For $1\le t\le8$, the union bound gives a failure probability over matrices of at most
\[
 \min\{1,(2^{3j}-1)2^{-2n}\}
 \le\min\{1,8^{j-2n/3}\}\le t^{j-2n/3}.
\]
The last step follows by considering the two signs of the exponent.
Under the message law, $|E|$ is binomial with parameters $4n$ and $1/8$ independently of the random matrix.
The mean failure probability is at most $((7+t)/8)^{4n}t^{-2n/3}$.
The logarithmic derivative has the sign of $5t-7$, so at the minimizing $t=7/5$ this equals $\rho^{n/3}$, where
\[
 \rho=(21/20)^{12}(5/7)^2,\qquad
 \rho^8<1/2
 \quad\text{since}\quad 2\cdot21^{96}\cdot5^{16}<20^{96}\cdot7^{16}.
\]
Some matrix does at least as well as the mean, giving even $2^{-n/24}$.
\end{proof}

\heading{Matching bounds for the restriction test}
Put $p_j=\binom{4n}{j}7^{4n-j}8^{-4n}$ and $q=\lfloor 2n/3\rfloor$.
Every matrix fails for $j=q+1$ since $3j>2n$.
Conversely the same random-matrix bound gives
\[
 p_{q+1}\le \min_H\Pr\{\text{restriction fails}\}
 \le \sum_{j=0}^{q}p_j 2^{3j-2n}+\sum_{j=q+1}^{4n}p_j
 = O(p_{q+1}).
\]
Indeed $p_{j+1}/p_j=(4n-j)/(7(j+1))\le5/7$ for $q+1\le j<4n$.
In the first sum the ratio of a term to the next is at most $7/40$, since $j+1\le2n/3$ for $j<q$.
The last term of the first sum is at most $p_q$, and $p_q/p_{q+1}=7(q+1)/(4n-q)$ is bounded.
Stirling's formula at $q+1=4n/6+O(1)$ gives $p_{q+1}=\Theta(n^{-1/2}\rho^{n/3})$.
This order is sharp for the rank test with $2n$ syndrome bits. It gives no converse for other network codes.

\heading{The whole box}
Fix a matrix as in Lemma~\ref{lem:syndrome} before drawing the messages.
The encoder $p_A$ does not need the erasure locations.
Only $T$ can err, so the lemma bounds the joint error.
For $r\in\boxrates$, choose subsets of the four message sets of sizes $2^{\lfloor nr_i\rfloor}$ uniformly and independently.
Each tuple has the same inclusion probability, so the expected fraction of erroneous tuples on the restricted product equals the original fraction.
A fixed product does at least as well, at a loss of less than one bit per source per block.
Replace any estimate outside a restricted alphabet by a fixed member of it. This preserves every previously correct tuple in the product.
This proves $\Rvan(G)=\boxrates$.

At $X=Y=0$ and fixed $\beta$, both point lists are independent of the slope vector and $2^{2n}$ syndrome labels cannot distinguish $2^{12n}$ slopes.
This collision explains the failure of this code at zero error.
Lemma~\ref{lem:count} rules out every replacement code as well.

\section{Attaining the zero-error region}\label{sec:binary}

Let $f=(2,2,2,3)$ and let $\mathbf e_i$ be the $i$th unit vector.
Starting at $b$ and reducing just one rate until $F=167$ gives the four points
\begin{equation}\label{eq:vertices}
 b^{(i)}=b-\frac{1}{f_i}\mathbf e_i,\qquad i\in\{C,X,Y,K\}.
\end{equation}
We realize these points with binary linear codes of lengths two and three.
The constraint is that $L_A$ and $L_B$ must interpret the same mask on $W$ with the same auxiliary word $U$.
For example, if they know $L$ and $R$, respectively, sending $L+R$ on $U$ gives both receivers both strings.
The first three codes balance the two string lengths by adjoining bits of $C$.
In the last code, shortening $K$ frees one bit on $W$ for a parity that repairs three different missing bits.

\heading{Splitting the messages}
Throughout this section $+$ denotes bitwise XOR and parentheses denote concatenation.
Split
\[
 C=(Z,P,Q,H),\qquad X=(X_P,X_H),\qquad Y=(Y_Q,Y_H).
\]
The four parts of $C$ have lengths $z,p,q,h$ in bits.
The blocks $X_P,X_H,Y_Q,Y_H$ have lengths $p,h,q,h$, respectively.
Further split $Z=(Z_A,Z_B,Z_0)$ with first two lengths $i,j$ and $H=(H_A,H_B)$ with first length $\ell$.
The key $K$ has $24n-s$ bits.
Table~\ref{tab:binary} gives the parameters.

\begin{table}[ht]
\centering
\begin{tabular}{@{}crrrrrrrrrc@{}}
\toprule
Reduced & $n$ & $z$ & $p$ & $q$ & $h$ & $i$ & $j$ & $\ell$ & $s$ & Lengths of $(C,X,Y,K)$ \\
\midrule
$C$ & 2 & 5 & 18 & 18 & 6 & 0 & 0 & 5 & 0 & $(47,24,24,48)$ \\
$X$ & 2 & 6 & 18 & 19 & 5 & 0 & 1 & 5 & 0 & $(48,23,24,48)$ \\
$Y$ & 2 & 6 & 19 & 18 & 5 & 1 & 0 & 4 & 0 & $(48,24,23,48)$ \\
$K$ & 3 & 8 & 28 & 28 & 8 & 1 & 1 & 7 & 1 & $(72,36,36,71)$ \\
\bottomrule
\end{tabular}
\caption{Binary codes for the four points in~\eqref{eq:vertices}. A part of length zero is empty.}\label{tab:binary}
\end{table}

\heading{Encoding}
Define
\[
 L=P+X_P,\quad R=Q+Y_Q,\quad J=H+X_H+Y_H,\quad D=(Z,L,R,J).
\]
Write $S^{[s]}$ for the string obtained by deleting the first $s$ bits of $S$.
The words common to the two cases are
\[
 A=(X,P,Z_B,Z_0,H_A),\quad B=(Y,Q,Z_A,Z_0,H_B),\quad
 V=(X_P,Y_Q,(X_H+Y_H)^{[s]}).
\]
When $s=0$, set
\[
 U=(J,(L,Z_B)+(R,Z_A)),\qquad W=K+\pad(D).
\]
Right padding to $24n$ bits adds one zero in the $C$ row and none in the next two rows.
The sum in $U$ has equal-length operands since $p+j=q+i=12n-h$.
Their lengths are $18,19,19$ in these three rows.

When $s=1$, $Z_A,Z_B$ are single bits and $p=q=28$.
Let $J_1$ denote the first bit of $J$ and use
\[
 U=(J,L+R),\qquad W=(\theta,K+(Z,L,R,J^{[1]})),\qquad
 \theta=Z_A+Z_B+J_1.
\]
The public bit $\theta$ occupies the first position of $W$.
It lets a receiver that knows $J$ recover a missing bit of $Z$, and a receiver that knows $Z$ recover a missing bit of $J$.

All five words use only their allowed inputs.
In the four rows the lengths of $A,B,V$ satisfy
\[
 \begin{aligned}
 |A|&=(p+h)+p+z-i+\ell=26n,\\
 |B|&=(q+h)+q+z-j+h-\ell=24n,\\
 |V|&=p+q+h-s=21n .
 \end{aligned}
\]
Also $|U|=12n$ and $|W|=24n$, including $\theta$ when present.

\heading{Decoding}
Receiver $T$ reads $X,Y$ and all parts of $C$ from $A,B$ together.
Each of $T_X,T_Y,T_C$ uses $K$ to read $D$ from $W$.
In the last row it first reads $Z$ and then obtains $J_1=\theta+Z_A+Z_B$.
With $D$ and any two of $C,X,Y$, the formulas for $L,R,J$ give the third.
For instance $T_X$ computes $X_P=L+P$ and $X_H=J+H+Y_H$.

For $s=0$, $L_A$ can form $(L,Z_B)$ and $L_B$ can form $(R,Z_A)$.
Using $U$, both learn the other string and $J$.
Each already has $Z_0$, hence both obtain all of $D$.
For $s=1$, each first obtains $J,L,R$ from its own observation and $U$, then the missing bit of $Z$ from $\theta$, $J_1$ and the other bit.
These steps require no knowledge of $K$.
In both cases $L_C$ obtains $(Z,L,R,J^{[s]})$ directly from $C,V$.
All three can now undo the mask on $W$ to recover $K$.

\heading{Filling the region}
For $r\in\boxrates$ with $F(r)\le167$, set $\Delta=b-r$ and $d_*=F(\Delta)\ge1$.
The weights $\lambda_i=f_i\Delta_i/d_*$ are nonnegative and sum to one, and
\[
 \sum_i\lambda_i b^{(i)}=b-\Delta/d_*\ \ge\ r
\]
coordinatewise.
Concatenating blocks realizes any rational time fractions after clearing denominators and the block lengths $2,3$.
Taking limits and restricting the message sets gives every such $r$.
Since $1\le F(\Delta)\le3\sum_i\Delta_i$, the sum rate is at most $72-1/3=215/3$, attained in the last row.
On the ray through $b$ we have $F(\lambda b)=168\lambda$.
Together with Sections~\ref{sec:count} and~\ref{sec:field} this proves Theorem~\ref{thm:main}.

\heading{Equal rates and unit edges}
Suppose site $i$ holds $b_i$ independent messages of common rate $R$, all demanded wherever $i$ was demanded~\cite[Sec.~II]{LE11}.
The source and its destinations can treat the tuple as one uniform message of rate $b_iR$.
Hence $168R\le167$ at zero error.
Conversely, combining the four rows with multiplicities $(2,1,1,2)$ gives lengths $(334,167,167,334)$ in $14$ uses.
Twelve repetitions give exactly $72$ independent messages of $167$ bits over $168$ uses.
The field code splits into $72$ messages of rate one, which is optimal by the box bound.

An edge of integer capacity $u$ is equivalent to $u$ two-edge paths of unit capacity with distinct new internal vertices.
Forwarding the original word in $u$ parts of at most $n$ bits simulates the edge.
Conversely, the tail can pack all first-hop words into one word.
Each new vertex acts on just one of these words, so the head can simulate all $u$ functions.
Thus the symmetric suprema are unchanged. Since the capacities sum to $804$, the subdivided graph has $825$ vertices and $1\,608$ unit edges.
The counts in Theorem~\ref{thm:main} refer to the original graph.

\section{Zero-error discontinuity under edge removal}\label{sec:helper}

The qualitative implication from a separation to a zero-error discontinuity is due to Langberg and Effros~\cite[Theorem~3.1(a)]{LE20}, as restated in their proof of~\cite[Corollary~2]{LEund}.
Given a vanishing-error point, their reduction produces an instance with the original zero-error region in which adding one edge of any positive capacity restores that point at zero error.
We give a direct realization with a bounded number of bits.
The placement of a coordinator before a relay on one source branch and the covering idea follow the eight-vertex construction for a prescribed adder~\cite[Sec.~I-A and Theorem~3]{Mergen}.
Here all vertices remain programmable.

For a fixed matrix the rank test depends only on $X-Y$, whose zeros specify the missing slopes.
An observer of $X,Y$ can therefore test $X-Y+t$ without knowing $C$ or $K$ and tell a relay on the $X$ branch which shift $t$ to apply.

\heading{The augmented graph}
We form $G_\delta$ from $G$ by making the original source vertex of $X$ a relay $r$ with the same six outgoing edges.
The new vertices are the source of $X$ and the observer $g$.
The edges $X\to r$, $X\to g$ and $Y\to g$ each have capacity $12$.
The only outgoing edge of $g$ is $g\to r$, of capacity $\delta$.
Deleting it gives $G_0$.
For $\delta>0$ there are $23$ vertices and $45$ edges, with $g,r$ in that order before the original encoders.
A literal capacity of zero permits only a constant word and is equivalent to deletion.

\begin{samepage}
\begin{corollary}\label{cor:edge}
We have $\Rzero(G_0)=\Rzero(G)$ and $b\in\Rzero(G_\delta)$ for every $\delta>0$.
The zero-error sum capacity is $215/3$ at deletion and $72$ for all $\delta>0$.
For every $n\ge1$, the $n$-use payload at $b$ can be sent in $n+1$ uses with nine bits on $g\to r$ and a fixed syndrome matrix, or with five bits if the index may also select the matrix, whenever the edge admits the indicated budget.
The vanishing-average-error region is continuous at deletion in Hausdorff distance for the maximum norm.
\end{corollary}
\end{samepage}

\begin{proof}
After deletion, $g$ has no output and $r$ sees only a function of $X$.
The original source can simulate every outgoing word of $r$.
Conversely, forwarding raw $X$ to $r$ suffices for the codes of Sections~\ref{sec:field} and~\ref{sec:binary}.
Thus both regions at deletion equal the respective regions of $G$.

\heading{Nine bits with a fixed matrix}
For $H_n$ as in Lemma~\ref{lem:syndrome}, a difference $z\in\field^{4n}$ is bad if $H_n$ fails the rank test on the zero positions of $z$.
Since $X-Y$ is uniform, the bad fraction is at most $2^{-n/27}$.
One list of $512$ shifts $t_j$ suffices for all differences.
Indeed, if the $t_j$ are independent and uniform in $\field^{4n}$, so are the translates $z+t_j$ for each fixed $z$.
The expected number of $z$ for which every translate is bad is at most
\[
 2^{12n}\big(2^{-n/27}\big)^{512}=2^{-188n/27}<1.
\]
Since the number missed is a nonnegative integer, some list covers all differences.
We fix one such list before transmission and make it public, with indices $0,\ldots,511$.

The resulting code sends the $n$-use payload of Section~\ref{sec:field} in $n+1$ network uses.
The observer $g$ selects the first $j$ for which $X-Y+t_j$ is good and sends $j$ to $r$.
The relay substitutes $X'=X+t_j$ for $X$ everywhere, including on the direct side-information links to $T_Y,T_C$.
Encoders $p_A,p_W$ append the index to their usual words computed with $X'$.
Table~\ref{tab:routes} accounts for every edge carrying the index or leaving $r$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Edges & Data & Bits on each edge \\
\midrule
$X\to r,\ X\to g,\ Y\to g$ & Respective raw message & $12n$ \\
$g\to r$ & Index $j$ & $9$ \\
$r\to p_A,\ r\to p_W$ & $(X',j)$ & $12n+9\le12(n+1)$ \\
$r\to p_U,\ r\to p_V,\ r\to T_Y,\ r\to T_C$ & $X'$ & $12n$ \\
$A$ and its two outgoing copies & $(A(C,X'),j)$ & $26n+9\le26(n+1)$ \\
$W$ and its six outgoing copies & $(W(C,X',Y,K),j)$ & $24n+9\le24(n+1)$ \\
\bottomrule
\end{tabular}
\caption{Routing the nine-bit index. The remaining edges keep their $n$-use budgets.}\label{tab:routes}
\end{table}

Receiver $T$ learns $j$ through $A$ and recovers $(C,X',Y)$ since the restriction test passes.
Receiver $T_X$ learns $j$ through $W$ and recovers $X'$.
Both subtract $t_j$ to return the original $X$.
Receivers $T_Y,T_C$ use $X'$ directly, and all three key decoders remain exact.
These identities hold pointwise even though the selected $X'$ and $Y$ may be dependent.

For every fixed $\delta>0$, $\lfloor\delta(n+1)\rfloor\ge9$ for all sufficiently large $n$.
The actual rate vector is $nb/(n+1)$, so $b$ belongs to the zero-error \emph{closure}.
The index has asymptotically zero rate. Deletion, however, permits just one possible word.

\heading{Five bits with a choice of matrix}
For each $a\in\field$ take the shift $a\one$ and three independent fair binary matrices of the size in Lemma~\ref{lem:syndrome}, all $24$ matrices mutually independent.
For a fixed difference $z$, the eight sets $E_a=\{i:z_i+a=0\}$ partition the $4n$ positions.
Each matrix for $a$ fails with probability at most $(2^{3|E_a|}-1)2^{-2n}$, strictly less than $2^{3|E_a|-2n}$.
The probability that all $24$ choices fail for this $z$ is therefore strictly less than
\[
 \prod_{a\in\field} 2^{3(3|E_a|-2n)}
   =2^{3(12n-16n)}=2^{-12n}.
\]
A union bound over all $2^{12n}$ differences now gives a probability strictly below one.
Fix a family that works for every $z$.
Using the public rank tests, $g$ selects the first successful pair in a fixed order.
The five-bit index for this pair follows Table~\ref{tab:routes} with $5$ in place of $9$.
Now $p_A$ and $T$ use the indexed matrix, and $r,T,T_X$ can read the shift.
Both policies use only $\field_8$ for the point coordinates. Section~\ref{sec:further} reduces the budget by using two fields.

\heading{The two error criteria at deletion}
In an arbitrary length-$n$ code on $G_\delta$, the individual bounds for $C,K,X$ still hold.
Indeed $g$ observes only $X,Y$, and with $C,Y,K$ fixed only the input from $r$ to $p_A$ can convey $X$ to $T$.
With $C,X,K$ fixed, the edge $Y\to p_B$ and the transcript on $g\to r$ together determine the view of $T$.
Thus $(1-\epsilon)N_Y\le 2^{n(12+\delta)}$, giving $r_Y\le12+\delta$ in the limit.
With $C,K$ fixed, the two capacity-$12$ inputs $r\to p_A$ and $Y\to p_B$ determine that same view, so
\[
 (1-\epsilon)N_XN_Y\le 2^{24n},\qquad r_X+r_Y\le24
\]
where the rate inequality is in the limit.
Thus the sum rate is at most $72$ for either criterion, attained in the zero-error closure for $\delta>0$.

Ignoring the helper gives $\boxrates\subseteq\Rvan(G_\delta)$.
Clipping the $Y$ rate at $12$ sends each point of $\Rvan(G_\delta)$ into $\boxrates$ with a change of at most $\delta$ in maximum norm.
This proves continuity at deletion for vanishing error.
At zero error, the distance from $b$ to the deleted region is exactly $1/9$ in that norm.
Indeed, $F(b)-167=1$ and the weights sum to nine. Decreasing every coordinate by $1/9$ attains the bound.
\end{proof}

\section{What the helper can transmit}\label{sec:further}

There are two uses for the link $g\to r$.
A bounded index suffices to coordinate $X$ and $Y$.
A linear number of bits can also carry part of the message of $Y$.
We first determine the region when both uses are allowed, then reduce the cost of coordination alone.

\subsection{The full region at positive capacity}\label{sec:positive}

For every $\delta>0$, put $t=\min\{\delta,12\}$ and $b_u=(24,12-u,12+u,24)$ for $0\le u\le12$.
We claim that
\[
 \begin{aligned}
 \Rzero(G_\delta)=\Rvan(G_\delta)
  =\{r\ge0 : {}&r_C,r_K\le24,\quad r_X\le12,\\
                &r_Y\le12+t,\quad r_X+r_Y\le24\}.
 \end{aligned}
\]
The converse was proved in Section~\ref{sec:helper}.
Every vector on the right is dominated by $b_u$ with $u=\max\{0,r_Y-12\}$.
The difficulty in attaining this segment is that an edge spending all its bits on $Y$ might have no room for coordination.

\heading{A block with $X$ constant}
The source of $Y$ can now choose $(x,y)$ as a \emph{single} message.
The Cartesian-product restriction of the introduction no longer applies to these two coordinates.

At length $m$, at least $(1-2^{-m/27})2^{24m}$ pairs pass the restriction test of Section~\ref{sec:field}, independently of $C,K$.
The whole set of good pairs can therefore serve as the alphabet at $Y$.
The source of $Y$ sends $y$ on its original outgoing links and $x$ to $g$.
The helper carries the $12m$ bits of $x$ to $r$, which supplies $x$ wherever the field code expects $X$.
The sources $C,K$ keep their full alphabets.
Receiver $T$ recovers both components of the new message together with $C$.
Receiver $T_Y$ already sees $x$ from $r$ and reconstructs $y$.
The demand at $T_X$ is constant, and $T_C,L_A,L_B,L_C$ decode as before.

\heading{One budget for the whole block}
Fix $0<u<12$ with $u\le\delta$.
For sufficiently large total length $N$, allocate $m=\lfloor(uN-5)/12\rfloor$ positions to the preceding code and the other $N-m$ to the five-bit code with payload length $N-m-1$.
Both payload lengths tend to infinity.
The helper sends one concatenated word of $12m+5\le\delta N$ bits.
Every other edge fits by adding its two budgets.
Taking products of the component message sets gives rates tending to $b_u$, since $m/N\to u/12$.
Corollary~\ref{cor:edge} gives $b_0$ for every positive $\delta$, and the good-pair code alone gives $b_{12}$ when $\delta\ge12$.
This proves the claim.

The Hausdorff distances in maximum norm to the respective regions at deletion are
\[
 \begin{aligned}
 d_{\rm H}(\Rvan(G_\delta),\Rvan(G_0))&=t,\\
 d_{\rm H}(\Rzero(G_\delta),\Rzero(G_0))&=\max\{t,1/9\}.
 \end{aligned}
\]
Indeed both smaller regions are contained in the larger one.
The point $b_t$ forces distance at least $t$ by its $Y$ coordinate, and clipping that coordinate suffices for vanishing error.
At zero error $b$ also forces distance $1/9$.
For the reverse bound put $a=\max\{t,1/9\}$ and replace $r_i$ by $\max\{0,r_i-a\}$.
The resulting vector lies in $\boxrates$ since $a\ge t$.
If any coordinate vanishes, its missing contribution relative to $b$ is at least $24$.
Otherwise $F$ decreases by $9a\ge1$ from at most $168$ because $r_X+r_Y\le24$.

\subsection{Four bits with a common syndrome matrix}\label{sec:four}

For every $n\ge1$ with $2^{\delta(n+1)}\ge15$, the $n$-use payload at $b$ fits in $n+1$ uses with a fifteen-letter alphabet on $g\to r$.
Four bits identify one of fifteen shifts of $X$, all using the same binary matrix.

The independence used in the five-bit argument can fail for a common matrix.
For instance, if the erasures shared by two shifts support a linear dependence among the columns, both shifts fail.
Over $\field_{16}$ distinct translations ensure that at most one shift erases a given slope.
A coordinate over $\field_8$ saves more space per bit on $V$ but can lose its slope for two shifts.
We vary the pairing across these coordinates to limit the overlap for each pair.

\heading{Fitting the words}
For $n=2k+p$, $p\in\{0,1\}$, we replace the $4n$ coordinates over $\field_8$ by
\[
 m=4k+4p=2n+2p\quad\text{over }\field_8,
 \qquad \ell=3k\quad\text{over }\field_{16}.
\]
We call these coordinates small and large, respectively.
For even $n$, dividing the slope bits equally between the two fields keeps $V$ within budget and limits the total number of erased slope bits across all fifteen shifts to $18n$, counting repetitions.
With fixed binary bases, each vector still has $3m+4\ell=12n$ bits.
The point and quadratic formulas apply separately in each coordinate.
There are $36$ and $136$ possible unordered pairs, respectively.
Grouping four small coordinates with three large ones costs at most $42$ bits on $V$, since
$36^4\cdot136^3<2^{42}$.
The remaining $4p$ small coordinates cost at most $21p$ bits.
Thus $V$ fits in $21n$ bits.

Let $H$ have $h=2n+22$ rows and $12n$ columns.
The word on $A$ uses $24n+h+4=26(n+1)$ bits including the index.
Routing the index as in Table~\ref{tab:routes} requires one letter on $g\to r$, $12n+4$ bits on each indexed link from $r$, and $24n+4$ bits on $W$ and its copies.
The budgets on $B,U$ are unchanged.
We need one matrix $H$ such that for every difference $z=X-Y$ there is a shift $j$ passing the restriction test. The shift may depend on $z$.

\heading{Pairing the shifts}
We first index sixteen translations $t_j$ of the product space by $j\in\bits^4$.
On every large coordinate the sixteen translations are distinct.
On each small coordinate a nonzero $v\in\bits^4$ pairs $j$ with $j+v$.
We assign the eight pairs bijectively to the eight translations of $\field_8$.
Successive small coordinates cycle through the fifteen nonzero values of $v$ in a fixed order.
Any two labels are paired on at most $\lceil m/15\rceil$ coordinates, since their sum determines $v$.
Omitting label $0$ leaves the fifteen choices $X'=X+t_j$.

For the existence proof we take the entries of $H$ to be independent fair bits.
For a fixed $z$, let $D_j$ be the slope-bit positions in coordinates where $z+t_j$ vanishes.
Each small coordinate contributes three bits to each of at most two sets and each large coordinate contributes four bits to at most one set, so
\[
 \sum_{j\ne0} |D_j|\le 6m+4\ell=18n+6p.
\]
If all shifts fail, each $D_j$ supports a nonzero binary vector $u_j$ in the kernel of $H$.
The probability that a random row annihilates all the witnesses depends on their rank.
We count linearly independent tuples and minimal dependences separately.

\heading{Independent witnesses}
There are at most $2^{18n+6p}$ choices of the vectors for a given $z$.
For any linearly independent choice a random row annihilates all fifteen with probability $2^{-15}$.
Summing over all differences bounds the probability of such a failure by
\[
 2^{12n+18n+6p-15h}=2^{6p-330}\le 2^{-324}.
\]

\heading{A minimal dependence}
Otherwise take a minimal dependent set $S$ of $s\ge2$ labels.
Its vectors sum to zero and have rank $s-1$.
A large coordinate can occur in only one vector, so all its entries vanish.
At a small coordinate the only possible nonzero entries are two identical three-bit strings on a single pair of labels in $S$.
Discard the witnesses outside $S$.
The pattern just described counts the possible tuples on $S$ over \emph{all} differences at once, so there is no factor $2^{12n}$ in this part of the bound.

For $2\le s\le7$, consider the $\binom{s}{2}$ pairs in $S$.
Each pair has at most $\lceil m/15\rceil$ available positions.
Choose a three-bit string, possibly zero, for each such pair and position.
Ignoring incompatibilities only increases the count.
The binary logarithm of the number of choices is bounded by
\[
 3\binom{s}{2}\lceil m/15\rceil
 \le (s-1)\frac{s(n+8)}5\le(s-1)(2n+12).
\]
For $s\ge8$ there are at most $1+7\cdot7=50$ patterns per small coordinate. Besides the all-zero pattern, we can choose one of the seven surviving pairs and a nonzero three-bit string.
The logarithm is at most $6m\le12n+12\le(s-1)(2n+12)$.
For either count we retain only tuples of rank $s-1$.
Each survives all $h$ rows with probability $2^{-h(s-1)}$.
A union bound over $S$ now gives
\[
 \sum_{s=2}^{15}\binom{15}{s}2^{-10(s-1)}
 \le \frac{15^2}{2^{10}}\sum_{i\ge0}(15/2^{10})^i < \tfrac12 .
\]
Together the two bounds are less than one.
Fix a successful matrix before transmission.
The observer tests the fifteen restrictions and sends a successful label.
The pointwise decoders and the inverse shift work as in Section~\ref{sec:helper}.

\heading{Lower bounds at zero error}
Both lower bounds below require zero error. With vanishing error, Section~\ref{sec:field} attains $b$ without any helper.
For the full $n$-use payload above, keep all line sequences and all abscissa vectors as legal independent inputs.
With the following restriction on the observations, at least six labels are necessary for $n\ge58$, so coordination requires at least three whole bits.
Suppose the observer selects a label $j$ using only $X,Y$ and $T$ sees only the label, the two point lists at $x_j(X)$ and $Y$, and a further word of at most $2^{2n+22}$ possible values.
Here $x_j$ can be any prescribed map and the further bits can be arbitrary functions of the messages.

Suppose at most five labels are available.
We will choose a single $Y$ that forces coincident abscissae on a different group of coordinates for each label, so that each group hides more slope bits than the supplementary word can reveal.
To construct the five groups, partition the coordinates so that their slope-bit counts $d_i$ differ by at most one.
The smallest group has $\lfloor12n/5\rfloor$ bits, which exceeds $2n+22$ exactly when $n\ge58$.
To realize these counts with whole coordinates, first put $d_i\bmod 3$ large coordinates in group $i$.
This fits since $\ell\ge87$ and each $d_i\ge139$.
The remaining large coordinates come in triples, since $4\equiv1\pmod 3$ and $\sum_i d_i=3m+4\ell$.
Place each triple in any group with at least twelve bits free.
Such a group exists since the total free space is always at least $3m\ge348$.
The remaining spaces are multiples of three and take exactly the $m$ small coordinates.

For five or fewer labels, assign each label a different group.
Fix $X$ and choose $Y$ to equal $x_j(X)$ on the group assigned to $j$, simultaneously for every label.
The selected label is now fixed independently of $C$.
Vary the slopes on its group and adjust the intercepts to keep the first list fixed.
The second list also stays fixed, because the abscissae coincide on that group.
There are more than $2^{2n+22}$ such line sequences, so two choices of $C$ give the same view at $T$.
This six-label bound uses both the full payload and the prescribed observations at $T$.

For unrestricted zero-error codes, the converse after deletion rules out a one-letter helper alphabet for this payload once $n\ge168$, since then $168n>167(n+1)$.
At $n=167$ the $168$-use construction in Section~\ref{sec:binary} attains exactly this payload without help.

What is the smallest fixed helper alphabet for unrestricted codes approaching $b$ at zero error?
Even the closed region at deletion excludes $b$, so a one-letter alphabet cannot suffice.
The gap between the lower bound of two letters and the construction with fifteen remains open.

\section{Comparisons and verification}\label{sec:comparison}

\heading{Product structure}
Chandler's palette argument~\cite[Sec.~2, Lemma~10]{Chandler} uses induced matchings in a chosen bipartite graph.
Here two missing-message demands give ordinary matchings inside a fiber.
The disjointness of their completions in~\eqref{eq:area} comes from a separate receiver and the full Cartesian product of the source sets.
A related distinction appears in the sufficient conditions for local edge removal of Wei, Langberg and Effros~\cite[Theorems~1--3]{WLE}.
A large set of correct inputs alone gives no guarantee of a comparably large product on which a transcript can be fixed.

\heading{Coordination}
Chan and Grant~\cite[Theorem~3.1 and Sec.~III-C]{CG14} distinguish the colocated problem from a network with extra links from a common source vertex.
Their asymptotic rate convention can allow sublinear transcripts on links of limiting rate zero.
The single-bit example of Langberg and Effros~\cite[Corollary~3.1]{LEbit} concerns maximal error with a fixed contraction multiple-access channel.
The positive-rate construction in~\cite[Sec.~1.2]{coord} covers inputs by translates and notifies all original source sites and sinks.
For coordination at $b$ our observer tests only the difference $X-Y$ and sends one index to a single relay.
Once that edge is deleted, the encoder producing $A$ again has access only to $C,X$.

\heading{Other capacity questions}
Undecidability of a multiple-unicast threshold separately for the two criteria~\cite{threshold} does not imply that their answers differ on the same graph.
A one-symbol finite-width penalty in linear index coding can disappear upon normalization~\cite[Theorem~4.10]{finitewidth}.
The gap in~\eqref{eq:plane} persists under normalization.

\heading{Verification scope}
The Lean~4 companion proves Theorem~\ref{thm:main}, Lemmas~\ref{lem:count} and~\ref{lem:syndrome}, and Corollary~\ref{cor:edge} for the operational model of Section~\ref{sec:graph}.
It includes the four boundary constructions, both helper policies in Section~\ref{sec:helper}, the equal-rate and unit-edge reductions, and the entropy bound in Appendix~\ref{sec:entropy}.
The helper selects a successful index, which need not be the first.
Additivity of the five bottleneck maps in the binary codes is proved separately.
The formal syndrome bound is $2^{-n/27}$. The optimized moment and matching probability estimate in Section~\ref{sec:field}, as well as the results in Section~\ref{sec:further}, are analytic refinements outside the formalization.

The companion program checks the graph, selected table entries, binary decoding by row-space containment, scalar field identities, and finite instances of the counting and erasure arguments.
It also checks the arithmetic and pairing schedule in the four-bit construction.
The existence of matrices for all lengths in that construction follows from the argument in Section~\ref{sec:further}.

\appendix
\section{An entropy proof of the converse}\label{sec:entropy}

We derive~\eqref{eq:count} again to identify precisely how the conditional resampling in~\cite[Theorem~2]{KR11} and~\cite[Theorem~1, (I3)]{KR13} enters the network bound.
All entropies are in bits for a single deterministic zero-error code.
Put $M=(C,X,Y)$.
Conditional on $C,W,K$, the value of $A$ determines $X$ by injectivity of $A(c,\cdot)$, and then $T_Y$ determines $Y$.
Interchanging the two observations and using $T_X$ gives
\[
 H(A\mid C,W,K)=H(B\mid C,W,K)=H(M\mid C,W,K).
\]

Keep the law of $(C,W,K)$ and sample $A',B'$ independently given this triple from the original conditional marginals of $A,B$.
Every resulting pair comes from some $x$ and some $y$ with the same $c$.
The tuple $(c,x,y)$ is valid even if it produces a different $w$.
Thus $T$ recovers $C$ from $(A',B')$ alone.
By the chain rule and conditional independence,
\[
 \begin{aligned}
  H(C\mid W,K)+2H(M\mid C,W,K)
    &= H(A',B'\mid W,K)\\
    &\le H(A\mid W,K)+H(B\mid W,K).
 \end{aligned}
\]
Since $C$ is a component of $M$, the left side is $2H(M\mid W,K)-H(C\mid W,K)$.
Independence of $K$ from $M$ and determinism of $W$ give $H(M\mid W,K)=H(M)-H(W\mid K)$.
For $P=A,B$ use $H(P\mid W,K)=H(P)+H(W\mid P,K)-H(W\mid K)$ and cancel to obtain
\[
 2H(M)\le H(A)+H(B)+H(W\mid A,K)+H(W\mid B,K)+H(C\mid W,K).
\]
Exact recovery at $T_C$ yields $H(W\mid K)\ge H(W\mid X,Y,K)\ge H(C\mid X,Y,K)=H(C)$.
Consequently
\[
 H(W\mid C,K)-H(C\mid W,K)=H(W\mid K)-H(C)\ge0 .
\]
Thus $H(W\mid C,K)$ can replace $H(C\mid W,K)$ in the upper bound for $2H(M)$.

For $(P,Z)$ equal to $(A,U),(B,U)$ or $(C,V)$, the pair is independent of $K$ and the corresponding key receiver recovers $K$ from $W,P,Z$.
It follows that
\[
 \begin{aligned}
  H(W\mid P,K)&\le H(Z)+H(W\mid P,Z,K)\\
              &= H(Z)+H(W\mid P,Z)-H(K)\\
              &\le H(Z)+H(W)-H(K).
 \end{aligned}
\]
Applying these three bounds gives
\[
 2H(M)+3H(K)\le H(A)+H(B)+2H(U)+H(V)+3H(W).
\]
By independence and uniformity, $H(M)=\log_2(N_C N_X N_Y)$ and $H(K)=\log_2 N_K$.
Bounding each edge entropy by the logarithm of its image size gives~\eqref{eq:count}.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\end{document}